\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype}
\usepackage[margin=1.04in]{geometry}
\usepackage{xcolor,etoolbox}
\usepackage[colorlinks=true,allcolors=blue!45!black,hypertexnames=false]{hyperref}
\makeatletter
\patchcmd{\@maketitle}{\null}{\relax}{}{}
\patchcmd{\@maketitle}{\vskip 2em}{\vskip 0pt}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .6em}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip .35em}{}{}
\makeatother
\allowdisplaybreaks
\hypersetup{pdftitle={Inverse branches and Blumenthal's maximum-modulus problem},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\st}{^{\#}}
\title{Inverse branches and Blumenthal's maximum-modulus problem}
\author{Christopher D. Long}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For complex polynomials with equal radial maximum moduli we recover
equivalence when either end of the coefficient sequence has two adjacent
nonzero terms, in a class with a gap of two, and under a symmetric
monodromy hypothesis. In particular the conclusion holds through
degree five. We also give an inverse continuation criterion for entire
functions with a nonzero linear term. The general polynomial and entire-function questions
remain unresolved by these arguments.
\end{abstract}

\section{Statement and normalization}
Write $M_f(r)=\max_{|z|=r}|f(z)|$ and $f\st(z)=\overline{f(\bar z)}$.
Equivalence allows input and output rotations and passage to $f\st$.
The historical question is discussed in \cite{BV,HL,HTW}.
Hayman, Tyler and White \cite{HTW} prove polynomial uniqueness for
at most four nonzero terms and a local theorem for a class of real
entire functions. In particular, the four-term theorem already covers the sparse quintic left after the adjacent-coefficient test. We include its short direct calculation to make the low-degree deduction self-contained. Our degree refers to the polynomial after removing a possible initial monomial.

Suppose $M_f=M_g$ for all $r>0$. The zero polynomial and monomials are
immediate by the leading asymptotics at both ends. Otherwise divide out
the common order of vanishing, normalize each constant term to one,
and write the resulting polynomials again as $f,g$. Write $d$ for their
common degree. The first positive exponent $k$ and the modulus of its
coefficient agree, since $M_f(r)=1+|a_k|r^k+O(r^{k+1})$ at zero.
The analogous assertion at infinity follows by replacing each polynomial
by $z^df(1/z)/a_d$ and its counterpart, since the leading moduli agree.
Reversal preserves equivalence in both directions. Put
\[
 F(z)=zf'(z)/f(z),\qquad G(z)=zg'(z)/g(z).
\]
These have degree equal to the respective numbers of distinct roots,
since each distinct root $\alpha$ of multiplicity $m$ produces a simple
pole of residue $m\alpha$ and $F(\infty)=G(\infty)=d$.

\begin{theorem}\label{main}
Equivalence follows if $d\le5$, or if any of the following conditions
holds at either end (using reversal to put that end at zero).
\begin{enumerate}
\item $k=1$.
\item $k=2$ and all nonzero zeros of $F$ and $G$ have odd multiplicity.
\item $F$ has degree $n\ge5$, $k<n$, and its inverse branches have
full symmetric monodromy $S_n$.
\end{enumerate}
The roles of $f,g$ may be exchanged.
\end{theorem}

\section{An identity in a common splitting field}
At a point $z$ of maximum on $|z|=r$, angular stationarity makes $F(z)$
real. At a differentiability radius of $\log M_f$ it equals
$s=r(\log M_f)'(r)$, by differentiating the touching function along the
fixed ray. For small $r$ the maximizing points lie near one of the $k$
directions maximizing $\Re(a_k e^{ik\theta})$. Indeed
$r^{-k}\log |f(re^{i\theta})|$ extends real analytically to $r=0$ with
that limiting function. Its maxima there are nondegenerate. The implicit
function theorem gives $k$ real analytic candidates and comparison of
their Taylor series selects a maximizing arc on a whole interval
$0<r<\epsilon$. The same holds for $g$ and $s=k|a_k|r^k+O(r^{k+1})$
is strictly increasing there.

Let $x,y,u,v$ denote respectively the selected point for $f$, its
conjugate, the selected point for $g$, and its conjugate, as germs in
$s^{1/k}$. They solve the four inverse equations for $F,F\st,G,G\st$
over $\C(s)$ and satisfy
\begin{equation}\label{prod}
 xy=uv
\end{equation}
as algebraic germs, by equality on the positive interval. Take the common
splitting field $L$ and its Galois group $\Gamma$ over $\C(s)$. Use the
place over zero determined by the chosen Puiseux expansions. At this
place all branches are finite, and precisely $k$ branches of each
equation tend to zero, each with $s$-valuation $1/k$. For each of
$w=x,y,u,v$ let $A_w(\sigma)$ be one if $\sigma w$ tends to zero and
zero otherwise. Taking valuations gives
\begin{equation}\label{ind}
 A_x+A_y=A_u+A_v \quad\text{on }\Gamma .
\end{equation}
The action on each fiber is transitive by the degree formula for rational
maps. Averaging \eqref{ind} gives $2k/\deg F=2k/\deg G$.
Hence write $n$ for their common degree.

\begin{lemma}\label{mob}
If the stabilizer of $x$ equals that of $u$ or $v$, the polynomials
are equivalent. The same holds with $y$ in place of $x$.
\end{lemma}
\begin{proof}
After conjugating the relevant polynomials we may use $x,u$.
By Galois correspondence $\C(x)=\C(u)$, since $s=F(x)=G(u)$.
Thus $u=Ax/(1+Bx)$ by the degree-one criterion and vanishing at zero.
On the positive interval $|x|=|u|$, so $|A|=1$ and $|1+Bx|=1$.
If $B=0$ this is a rotation. Otherwise
$\bar x=-Bx/(\bar B(1+Bx))$, so $u$ is a fixed unit multiple of $y$.
In both cases equality of the corresponding logarithmic derivatives
on an arc is a rational identity. Integrating, or differentiating the
quotient, gives equivalence by the normalization at zero.
\end{proof}

For $k=1$ the four indicators are subgroup indicators of the stabilizers
themselves. By \eqref{ind} the stabilizer of $x$ is covered by the two
on the right. A group cannot be the union of two proper subgroups
(multiply elements in the two differences). Thus one contains it, and
equality follows from the common index $n$. This proves part 1.

\section{A gap of two}
Assume part 2. A loop about $s=0$, raised to a common odd multiple of
the other local degrees, gives an element $\tau$ acting in each system
as just the transposition of the two branches tending to zero.
Let $N\triangleleft\Gamma$ be generated by its conjugates. In each system
draw the edges given by these transpositions. The image of $N$ is the
product of the full symmetric groups on the connected components,
since edge transpositions generate each such group separately.
In a given system all components have the same size by transitivity.

For each selected $w$, let $B_w$ be its component, of size $m_w$.
It contains the two moved points $D_w$ of $\tau$ in that system.
On $N$ we have
\[
 A_w(\sigma)=\mathbf1_{D_w}(\sigma w),\qquad
 \mathop{\rm mean}_{N} A_w=2/m_w.
\]
Conjugation of coefficients and Puiseux germs preserves $N$ (the loop
is inverted), giving $m_x=m_y$ and $m_u=m_v$. Thus \eqref{ind} gives
a common $m$.

Suppose $m\ge3$. In the permutation space of each $B_w$ let $V_w$
be the subspace with coordinate sum zero. It is an irreducible
$N$-module, since the image is $S_m$ and the differences of coordinates
span it. The function $A_w-2/m$ is a matrix coefficient of $V_w$, using
the centered coordinate vector of $w$ and centered indicator of $D_w$.
By orthogonality of matrix coefficients \eqref{ind} holds separately
after centering in each isomorphism class. At the identity each centered
term equals $1-2/m>0$. Thus the numbers of terms from the two sides
in each class agree.

In a fixed class the block actions can be identified equivariantly.
Indeed the standard representations are faithful on the symmetric
images, so their kernels in $N$ agree. The resulting isomorphism of
symmetric groups takes transpositions to transpositions, since it does
so for $\tau$ and they are conjugate. Such an isomorphism comes from a
bijection of letters. To see this, take the $m-1$ transpositions at one
letter. Their images pairwise fail to commute and generate $S_m$, so
they form a star. The only competing configuration, a triangle when
$m=4$, does not generate $S_4$. The star determines the bijection.
It is unique since the centralizer of the natural $S_m$ action is trivial.

Under this identification $D_w$ is always the same pair $D$. The
identity in this class says that the two multisets of selected letters
have equal counts on $\sigma^{-1}D$ for every $\sigma\in N$.
All pairs occur, and pair sums determine a vector in dimension $m\ge3$.
Thus $x$ matches $u$ or $v$, say $u$, by the equivariant bijection.
If $\gamma\in\Gamma$ fixes $x$, it preserves $B_x$ and transports the
bijection to another $N$-equivariant bijection onto $\gamma B_u$
by normality. Distinct blocks in the same system have different action
kernels because the image is a direct product. Hence $\gamma B_u=B_u$
and uniqueness gives $\gamma u=u$. Equal indices and Lemma~\ref{mob}
finish this case.

If $m=2$, the block partition gives a degree-two intermediate step
$\C(x)/L^{\operatorname{Stab}_\Gamma(B_x)}$ by orbit--stabilizer.
Its nonidentity automorphism is a M\"obius involution $J$ with
$F\circ J=F$. It swaps the two germs at zero, so $J(0)=0$ and
$J(z)=-z/(1+Bz)$. For a root $\alpha$ of multiplicity $q_\alpha$,
comparison of residues gives
\[
 q_{J\alpha}=q_\alpha\,\alpha J'(\alpha)/J(\alpha)
             =q_\alpha/(1+B\alpha).
\]
If $B\ne0$, each $t=1+B\alpha$ is positive real and different from one.
There are no fixed roots. Each pair contributes
$q_\alpha(t-1)(1-t^{-2})>0$ to $B\sum_\alpha q_\alpha\alpha$.
The coefficient of degree $d-1$ is therefore nonzero and part 1 applies
after reversal. This argument applies equally to $g$. If both
involutions have $B=0$, both polynomials are even by the logarithmic
derivative identity. Descend by $z^2$, apply part 1 and lift the rotation
or reflection. This proves part 2.

\section{Full symmetric monodromy}
Assume part 3. On $\Gamma$ center each function in \eqref{ind} by
subtracting $k/n$. For $x$ the resulting function is a nonzero
coefficient of the irreducible standard module of dimension $n-1$,
and likewise for $y$ with its own module. Project onto the coefficient
space of the $x$ module. At the identity the left side contributes at
least $1-k/n$, by orthogonality (the $y$ term contributes either zero or $1-k/n$). Hence the permutation module for
$u$ or $v$ contains this irreducible. Its dimension $n$ leaves room
only for the trivial summand besides this module. Its permutation
image is therefore also $S_n$ by equality of the action kernels
with the $x$ system and the order $n!$. Conjugation gives the same
conclusion for the other system.

As before separate the classes and identify their actions. Here
transpositions correspond because the permutation characters agree
and a transposition has exactly $n-2$ fixed letters. Within a class,
the centered identity is an identity of matrix coefficients with
vectors
\[
 b_w=e_w-\mathbf1/n,\qquad c_w=\mathbf1_{D_w}-(k/n)\mathbf1,
\]
where $D_w$ is the set of $k$ branches tending to zero in that system.
The different $D_w$ need not agree. By Schur orthogonality the map
from coefficient tensors to functions on the group is injective on
this irreducible representation. Thus the signed sum of
$b_w\otimes c_w$ vanishes. Any at most four distinct $b_w$ are
independent since $n\ge5$. Grouping by selected letter, the signed
sum of the $c_w$ at each letter vanishes. Its coordinate at that
letter counts each term with signed weight $1-k/n$. Hence $x$ has a
matching letter on the other side, proving part 3 by Lemma~\ref{mob}.

\section{Low degrees}
If part 1 does not apply at either end and $d\le5$, the only case
with two possible interior coefficients is
$f=1+az^2+bz^3+cz^5$. With at most one interior coefficient,
its modulus and exponent are known and it may be rotated to be
positive real. For $1+az^k+cz^d$ with $a>0$, the first contribution
of $c$ to $M_f$ is $r^d\max_{\zeta^k=1}\Re(c\zeta^d)$.
Indeed maximizing angles tend to these directions, and evaluating at
them gives the matching lower bound. Together with $|c|$ this determines
$c$ up to these rotations and conjugation, by distance to the nearest
point of a regular polygon. Binomials are immediate.

For the remaining quintic assume $ab\ne0$. Rotate to $a>0$ and choose
the sign of $z$ and conjugation so that $\Re b,\Im b\ge0$. The
coefficient of $r^3$ in $M_f$ is $\Re b$, by the same maximizing-direction
argument, and reversal gives $|b|$. Thus $a,b$ are determined.
If $\Re b=0$ the two local maxima have the same value through order
four and the fifth-order coefficients may separate them.
More explicitly, put $p=1+az^2+bz^3$. On the arcs near
$\eta=\pm1$ for $p$, write $z=\eta r e^{i\theta_\eta}$.
Stationarity gives $\theta_\eta=-3\eta(\Im b)r/(4a)+O(r^2)$.
Adding $cz^5$ changes the angle by $O(r^3)$ since the angular
second derivative of $\log|p|$ is of order $r^2$ there. Its effect
on the local maximum of $\log|f|$ relative to that of $\log|p|$ is
\[
 \eta\,\Re c\,r^5+\frac{15\Im b}{4a}\Im c\,r^6+O(r^7).
\]
This follows by evaluating $\Re(cz^5/p)$ at the old angle, since
the gain from shifting the angle is $O(r^8)$.
If $\Re b>0$ the positive arc wins. Otherwise the two old maxima
agree exactly by $z\mapsto-\bar z$, which permits choosing
$\Re c\ge0$. Even in a tie the sixth-order correction is the same.
Thus we recover $\Re c$ and, when $\Im b>0$, also $\Im c$.
For real $b$ the known $|c|$ leaves only conjugation. This completes
the proof of Theorem~\ref{main}.\hfill$\square$

\section{An extension to transcendental entire functions}

The subgroup argument has a version that allows infinite fibers. An
asymptotic value of a plane meromorphic function $F$ here means a limit of
$F(z)$ along a continuous curve tending to infinity.

\begin{theorem}
Let $f,g$ be entire functions with equal maximum moduli. After removing
their common zero at the origin if present and normalizing as above,
suppose $f'(0)\ne0$. Suppose $F$ and $G$ each have at most countably
many finite asymptotic values, with zero absent from both lists.
Then $f,g$ are equivalent.
\end{theorem}

\begin{proof}
We still have $k=1$ and the germ identity \eqref{prod}. Let $E$ be
the union of zero and the finite critical and finite asymptotic values
of all four logarithmic derivatives. It is countable and need not be
closed. Choose a small positive base value $s_0\notin E$ in the common
disc of the four inverse germs at zero.

All inverse branches at $s_0$ continue along every path in
$\C\setminus E$ starting there. Indeed, at a first obstruction a lift
either escapes to infinity, yielding an asymptotic value, or has a
finite cluster point. In the latter case a local inverse at the regular
cluster point continues the lift. More generally, at a critical cluster
point, a small disc about it has boundary mapping a positive distance
from the limiting value. Once the lift enters sufficiently late it
cannot leave, so shrinking discs show convergence. These are the usual
inverse path arguments \cite{Ere}.

Take as group the simultaneous permutations of the four fibers obtained
by loops in $\C\setminus E$ based at $s_0$. After any such loop, proceed
along a fixed path from $s_0$ to zero within the common disc, avoiding
$E$ except at its endpoint. Such a path exists since one can join two
points by two segments missing a prescribed countable set in their
interiors. All four continued branches have finite limits there by the
preceding argument and the exclusion of zero as an asymptotic value.
A branch tends to zero precisely when the loop fixed the original
branch, by the simple inverse at zero and reversal of the final path.
In that case its modulus is asymptotic to a positive constant times
$|s|$. Otherwise it tends in modulus to a positive constant.
Thus \eqref{prod} gives \eqref{ind} for the four stabilizer indicators.

For any subgroups $H_1,H_2,H_3,H_4$ with
$\mathbf1_{H_1}+\mathbf1_{H_2}=\mathbf1_{H_3}+\mathbf1_{H_4}$,
the unordered pairs coincide. Indeed their unions and intersections
agree. Every subgroup contained in the union of two subgroups lies in
one of them. Thus the maximal members are determined by the union
and, in the nested case, the smaller member by the intersection.
After conjugating $g$ if necessary the stabilizers of $x$ and $u$ agree.

For clarity, the group argument below needs only path lifting along the indicated paths. It does not require the exceptional values to form a discrete set.

Let $X=F^{-1}(\C\setminus E)$ and $U=G^{-1}(\C\setminus E)$,
with poles omitted. These are planes minus countable sets and are path
connected. From a path in $X$ starting at $x(s_0)$, project by $F$
and lift by $G$ starting at $u(s_0)$. Its endpoint depends only on the
endpoint of the original path, by equality of the stabilizers applied
to the loop obtained from two paths. The reverse construction is its
inverse. This defines a bijection $W:X\to U$. Near each point of $X$
it agrees on $X$ with a holomorphic local inverse of $G$ composed with
$F$, since sufficiently small discs minus countable sets are path
connected. These germs agree on overlaps by density, defining a
holomorphic map on an open neighborhood of $X$. It is injective there,
as two disjoint open sets with overlapping images would give an
overlap even after deleting countably many points.

This map extends meromorphically to the sphere. Indeed the remaining
exceptional set is closed and countable, including infinity if necessary.
Near each exceptional point the image misses a disc by injectivity
on a disjoint coordinate neighborhood. A target M\"obius transformation
makes the map bounded locally. A closed countable set is removable for
bounded holomorphic functions. For instance the relatively closed
set of nonextension points would, if nonempty, have an isolated point
by Baire's theorem, contradicting isolated removability. The bound in the transformed coordinate persists at each filled point by continuity. The extended
map has degree one by injectivity off a countable set. On the original
germs $u=W(x)$, so the circle argument of Lemma~\ref{mob} proves
equivalence.
\end{proof}

This includes $f=P\exp Q$ and $g=R\exp S$ for polynomials $P,Q,R,S$
under the stated first-coefficient condition, since their nonconstant
rational logarithmic derivatives multiplied by $z$ do not approach zero
at infinity after normalization. It also applies to pairs satisfying the
hypotheses with infinitely many zeros. For example, for
$f(z)=\cos(z+c)$ with $\sin c\cos c\ne0$, $F=-z\tan(z+c)$ has no
finite asymptotic value. Boundedness along an escaping curve would force
$\tan(z+c)\to0$, trapping its tail in a single one of the disjoint
small discs about $\pi\mathbb Z-c$.

\section*{Acknowledgment of AI assistance}
OpenAI ChatGPT was used to develop the argument, draft and revise the text, check the proof and search the literature.


\begin{thebibliography}{9}
\setlength{\itemsep}{3pt}
\bibitem{BV} P.~L. Butzer and L. Volkmann, Otto Blumenthal (1876--1944) in retrospect, \emph{J. Approx. Theory} \textbf{138} (2006), no.~1, 1--36, especially pp.~21--22. \href{https://doi.org/10.1016/j.jat.2005.09.013}{doi:10.1016/j.jat.2005.09.013}.
\bibitem{Ere} A. Eremenko, \href{https://www.math.purdue.edu/~eremenko/dvi/sing1.pdf}{Singularities of inverse functions}, lecture notes, revised 12 October 2021, Section~1.
\bibitem{HL} W.~K. Hayman and E.~F. Lingham,
\emph{Research Problems in Function Theory}, Fiftieth Anniversary Edition,
Problem Books in Mathematics, Springer, Cham, 2019.
\href{https://doi.org/10.1007/978-3-030-25165-9}{doi:10.1007/978-3-030-25165-9}.
See also \href{https://arxiv.org/abs/1809.07200}{arXiv:1809.07200}.
\bibitem{HTW} W.~K. Hayman, T.~F. Tyler and D.~J. White, The Blumenthal conjecture, in \emph{Complex Analysis and Dynamical Systems V}, Contemp. Math. \textbf{591}, American Mathematical Society, Providence, RI, 2013, 149--157. \href{https://doi.org/10.1090/conm/591/11833}{doi:10.1090/conm/591/11833}.
\end{thebibliography}
\end{document}